\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=24mm]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{26,67,107}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,
 pdfauthor={Konrad J. Swanepoel},
 pdftitle={Equilateral sets of order d log d in real Manhattan space}]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\relax\fi
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\GF}{\operatorname{GF}}
\newcommand{\one}{\mathbf 1}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\V}{\mathcal V}
\newcommand{\T}{\mathcal T}
\newcommand{\B}{\mathcal B}
\newcommand{\pr}{\mathbb P}
\title{Equilateral sets of order $d\log d$ in $\ell_1^d$}
\author{Konrad J. Swanepoel}
\date{}
\makeatletter
\renewcommand{\maketitle}{%
  \begin{center}
    {\LARGE\bfseries \@title}\\[8pt]
    {\large \@author}
  \end{center}}
\makeatother

\begin{document}
\lefthyphenmin=3 \righthyphenmin=3
\maketitle
\begin{abstract}
We construct at least $c\,d\log d$ equidistant points in real $\ell_1^d$
for every sufficiently large $d$. This matches the order of the upper
bound of Alon and Pudl\'ak. We use the nested cuts of Chalmers and
Ziegler. The main step is to cancel a mixed Fourier term in all
the cuts in which it appears by a single correction. The number of
coordinates needed for successive rounds of corrections decreases
geometrically.
\end{abstract}

\section{The result and a weighted version}

Write $e(\ell_1^d)$ for the largest size of a set in $\R^d$ in which all
distinct pairs have the same $\ell_1$-distance. The $2d$ points
$\pm e_1,\ldots,\pm e_d$ have mutual distance two.
Kusner asked whether $2d$ is best possible for every $d$
(see Guy~\cite[Problem~0, p.~197]{Guy}).
Chalmers and Ziegler~\cite{CZ} gave a negative answer by proving
$e(\ell_1^d)\ge c_0d\sqrt{\log\log d}$ for infinitely many $d$.
Alon and Pudl\'ak~\cite[Theorem~1.3]{AP} proved the upper bound $O(d\log d)$.

\begin{theorem}\label{thm}
There is an absolute constant $c>0$ such that $e(\ell_1^d)\ge c\,d\log d$
for every sufficiently large $d$. Thus $e(\ell_1^d)=\Theta(d\log d)$.
\end{theorem}

A binary space is a finite-dimensional vector space over $\F_2$.
On a binary space $V$ of order $N$ write $\chi_\xi(x)=(-1)^{\xi(x)}$
for $\xi\in V^*$, and $\Delta g=g(x)-g(y)$.
We say that weights $f(\xi)\ge0$ with $f(0)=0$ are \emph{realised in
$D$ coordinates} if some map $P:V\to\R^D$ satisfies
\begin{equation}\label{eq:real}
 \|P(x)-P(y)\|_1=\sum_{\xi\in V^*} f(\xi)(\Delta\chi_\xi)^2
 \qquad(x,y\in V).
\end{equation}
If every nonzero frequency has weight one, the distance is $2N$ for
$x\ne y$, since half the characters distinguish them. It suffices to make a fixed positive fraction of the weights equal, as follows.

\begin{proposition}\label{prop}
There are absolute constants $C,p>0$ and an integer $M\ge2$ such that,
for every sufficiently large power of two $k$, there are weights on
$N=2^{1400k}$ frequencies realised in at most $CN/k$ coordinates,
all in $[0,M]$, with some value $v\ge1$ occurring at least $pN$ times.
\end{proposition}

We first deduce the theorem from the proposition. For this deduction
we need only the bound $\log N=O(k)$ on the size of the space. The difficulty is to keep this bound
when combining several examples. We use successively smaller values
of $k$, since each example need only supply the weight still missing
after the preceding ones.

The proof of Proposition~\ref{prop} starts in Section~\ref{cuts}.
We put $k$ nested cuts into one coordinate and average over translations.
The resulting quadratic form in the character differences has mixed
terms. We cancel these by further chains of cuts. The key is that a
set gains translation symmetries as it grows. A correction involving
an older set can therefore be averaged over fewer translations.

\section{Equalising the weights}

Concatenating maps adds weights, and scaling a map by $a\ge0$ multiplies
its weights by $a$. In particular, one coordinate $2a\chi_\xi$ adds
weight $a$ at $\xi\ne0$, since $|\Delta\chi_\xi|=(\Delta\chi_\xi)^2/2$.
A binary linear map $\Phi:V^*\to U$ moves each weight at $\xi$ to
$\Phi(\xi)$ by replacing $P$ with $z\mapsto P(z\circ\Phi)$ on $U^*$.
Indeed $\chi_\xi(z\circ\Phi)=(-1)^{z(\Phi(\xi))}$, identifying $V^{**}$
with $V$. Weights with a common image add, and weights sent to zero
can be discarded.

The next lemma uses the squaring map as in Chalmers and
Ziegler~\cite[Section~4]{CZ}. It allows the scale in any one factor
to depend on the entries in all the other factors.

\begin{lemma}\label{lift}
Let $X_i$ be independent uniform elements of binary frequency spaces
$V_i$ of orders $q_i$. Suppose the weights $f_i$ on $V_i$ are realised
in $D_i$ coordinates. Write $X_{-i}$ for the tuple with $X_i$ omitted.
Suppose nonnegative functions $a_i$ satisfy
\[
 W=\sum_i a_i(X_{-i})f_i(X_i)\le1.
\]
For every power of two $q\ge\prod_i q_i$ with $q\ge2$ there are $q^2$
equilateral points in dimension at most
\begin{equation}\label{eq:cost}
 q^2\left(\frac1q+\pr(W<1)+\sum_i\frac{D_i}{q_i}\pr(a_i>0)\right).
\end{equation}
\end{lemma}

\begin{proof}
Put $q_0=\prod_i q_i$. Since $q$ and $q_0$ are powers of two and
$q\ge q_0$, we may identify the additive group of $P=\GF(q)$ with
the direct sum
\[
 U\oplus\bigoplus_i V_i,\qquad |U|=q/q_0.
\]
Indeed, both spaces have dimension $\log_2 q$ over $\F_2$. The $V_i$
need not be subfields. The summand $U$ allows us to increase $q$
while keeping the functions $f_i$ and $a_i$ fixed.

Fix $i$. For each $u\in U$ and each tuple $x_{-i}$ put
$c=u+\sum_{j\ne i}x_j$. For every $s\in P^\times$ take a copy of the
map realising $f_i$, scaled by $a_i(x_{-i})$, and move its frequencies by
\[
 z\longmapsto (sz,sz(c+z))\in P^2,\qquad z\in V_i.
\]
This is binary linear since $(z+z')^2=z^2+z'^2$. Omit copies with
zero scale.

To find the weight at $(w,y)$ with $w\ne0$, write
$y/w=u+\sum_j x_j$ in the direct sum. A contribution from position $i$
requires $w=sz$ and $y/w=c+z$. Uniqueness of the decomposition forces
$z=x_i$ and $c=u+\sum_{j\ne i}x_j$. If $x_i\ne0$, exactly one
$s=w/x_i$ works. If $x_i=0$, no $s$ works, in agreement with $f_i(0)=0$.
Summing over $i$ gives precisely $W(x)$. For fixed $w\ne0$, each tuple
$x$ occurs $|U|$ times as $y$ varies, once for each $u$. Thus the
fraction of these targets with weight less than one is $\pr(W<1)$.

Similarly, each tuple $x_{-i}$ gives $|U|$ choices of $c$. The number
of choices with positive scale is therefore
\[
 |U|\Big(\prod_{j\ne i}q_j\Big)\pr(a_i>0)
 =\frac{q}{q_i}\pr(a_i>0).
\]
Each such $c$ costs $(q-1)D_i$ coordinates. Dividing by $q^2$, the cost
for position $i$ is $(1-1/q)(D_i/q_i)\pr(a_i>0)$, bounded independently
of $|U|$. Finally, at each nonzero frequency of weight less than one,
raise the weight to one with a single character coordinate. This costs
at most $q(q-1)\pr(W<1)+q-1$ more, including the $q-1$ nonzero
targets with $w=0$. Together these bounds give \eqref{eq:cost}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm} assuming Proposition~\ref{prop}]
We build $W$ from independent blocks. At scale $t$ take $M$ copies of
the weights $f$ given by Proposition~\ref{prop} with parameter $t$.
For $A=\{x:f(x)=v\}$ put
\[
 G=\frac1{Mv}\sum_{i=1}^M f(X_i)\prod_{j\ne i}\one_A(X_j).
\]
If every entry is in $A$, then $G=1$. If exactly one is outside $A$,
only its term can contribute and $G\le M/(Mv)\le1$. Otherwise $G=0$.
Thus $0\le G\le1$ and $\pr(G=1)\ge p^M$.

Fix a positive integer $r$ with $(1-p^M)^r\le1/4$. Starting at a large power of two $k$,
use $r$ blocks at each scale $t=k/2^h$, $0\le h\le H$, stopping at a
fixed power of two $k_0=k/2^H$ large enough for the proposition.
In this order form
\[
 W=\sum_B G_B\prod_{A<B}(1-G_A)=1-\prod_B(1-G_B).
\]
Expanding each $G_B$ in the sum gives the form required in
Lemma~\ref{lift}, since the preceding blocks use disjoint variables.
A coefficient at scale $k/2^h$ can be positive only if every earlier
scale failed to produce a one, an event of probability at most $4^{-h}$.
Consequently
\[
 \pr(W<1)\le4^{-H-1}=\frac{k_0^2}{4k^2},\qquad
 \sum_i\frac{D_i}{q_i}\pr(a_i>0)
 \le\frac{rMC}{k}\sum_{h=0}^H2^{-h}.
\]
Also $\log_2\prod_i q_i=1400rM\sum_{h=0}^H k/2^h\le Lk$
for a constant $L$. Hence for \emph{every} power of two $q\ge2^{Lk}$
the lemma gives $q^2$ points in dimension at most $Bq^2/k$ for an
absolute constant $B$.

Take $k$ the largest power of two at most $(\log_2 d)/(2L)$ and $q$
the largest power of two at most $\sqrt{dk/B}$. For large $d$,
$q>\sqrt{dk/B}/2\ge\sqrt d\ge2^{Lk}$. The dimension is at most $d$.
Appending zero coordinates if necessary gives
$e(\ell_1^d)\ge q^2>dk/(4B)=\Omega(d\log d)$.
\end{proof}

\section{Nested cuts}\label{cuts}

We turn to Proposition~\ref{prop}. We recall two observations of
Chalmers and Ziegler~\cite{CZ}. First, a whole chain of sets
$S_0\subseteq\cdots\subseteq S_{k-1}$ in $V$ costs one coordinate,
since for $w_l\ge0$,
\[
 \left|\Delta\sum_l w_l\one_{S_l}\right|
   =\sum_l w_l(\Delta\one_{S_l})^2.
\]
Indeed, the nonzero differences all have the same sign.

Write $\widehat g(\xi)=|V|^{-1}\sum_xg(x)\chi_\xi(x)$. The characters
form an orthonormal basis for the uniform inner product, since a
nontrivial character sums to zero. Average the above distance over
simultaneous translations of $x,y$ by a subspace $\T\le V$.
This uses one coordinate per translation, scaled by $1/|\T|$.
Expanding the indicators in characters gives
$\sum_{\xi,\nu\ne0}G_{\xi\nu}\Delta\chi_\xi\Delta\chi_\nu$, where
\begin{equation}\label{eq:gram}
 G_{\xi\nu}=\one_{\{\xi|_\T=\nu|_\T\}}
   \sum_l w_l\widehat{\one_{S_l}}(\xi)\widehat{\one_{S_l}}(\nu).
\end{equation}
The first factor is the average of $\chi_\xi\chi_\nu$ on $\T$.
If all sets are invariant under $U\le\T$, averaging over coset
representatives costs only $|\T|/|U|$ coordinates.

A diagonal matrix gives precisely \eqref{eq:real}. Our chains will
cancel almost all mixed entries of their combined matrix. The second
observation deals with those that remain.

\begin{lemma}\label{pairs}
Suppose every cut used in \eqref{eq:gram} has zero Fourier coefficient
at every nonzero frequency trivial on $\T$. For a sum $G$ of such
matrices we may obtain weights $\sum_\nu|G_{\xi\nu}|$ by appending
at most twice as many coordinates as there are nonzero unordered
off-diagonal pairs.
\end{lemma}
\begin{proof}
For each $h\ne0$ the entries with $\xi+\nu=h$ sum to zero.
Indeed, they vanish unless $h|_\T=0$. In that case use
$\sum_\xi\widehat g(\xi)\widehat g(\xi+h)=\widehat{g^2}(h)=\widehat g(h)=0$
for each indicator $g$, by multiplying its character expansions.
The terms with $\xi=0,h$ vanish.

By symmetry the sum over unordered pairs also vanishes.
Thus we may pair a positive entry at $\{\xi,\nu\}$ with a negative one
at $\{\mu,\omega\}$ of the same frequency sum. The pairs are disjoint.
Put
\[
 g_\pm=\tfrac12\big(\chi_\xi-\chi_\nu\ \pm\ (\chi_\mu+\chi_\omega)\big).
\]
Since $\chi_\xi\chi_\nu=\chi_\mu\chi_\omega$, exactly one of the
difference and the sum inside is nonzero, so $g_\pm$ take values $\pm1$.
For $\sigma$ the smaller absolute entry, the two coordinates $4\sigma g_\pm$
therefore add distance
\[
 2\sigma\big((\Delta g_+)^2+(\Delta g_-)^2\big)
 =\sigma(\Delta\chi_\xi-\Delta\chi_\nu)^2+
  \sigma(\Delta\chi_\mu+\Delta\chi_\omega)^2 .
\]
This reduces both absolute entries by $\sigma$ and increases each
affected diagonal by $\sigma$. The zero sums are preserved and at
least one pair disappears at each step. In each row the diagonal increases by exactly the decrease in the
absolute off-diagonal sum. Since the initial diagonal is nonnegative,
this gives the stated weights.
\end{proof}

\section{The sets used in the chains}

Fix $k$ as in Proposition~\ref{prop}. Put
\[
 b=16,\quad Q=b^{100k},\quad F=\GF(Q),\quad E=\GF(b^{50k}),
 \qquad I=\{0,\ldots,k-1\}.
\]
We use the label space $\V=F^3\times E$ of order $N=Q^3|E|=2^{1400k}$
and translate by $\T=F^3\times\{0\}$. Partition $E$ arbitrarily into
classes of size $k$. Each class will use $O(Q^3)$ coordinates and
contribute at most $k$ frequencies at each restriction to $\T$.
The construction will ensure that at most two classes contribute to
any one nonzero frequency.

Recall that the roots of $X^{2^n}-X$ in an algebraic closure of $\F_2$
are distinct and form a field by the Frobenius identity. On this field
we use the character
$\psi(x)=(-1)^{\Tr(x)}$, where $\Tr(x)=\sum_{j=0}^{n-1}x^{2^j}$.
The trace is binary linear, takes values in $\F_2$, and is nonzero by
the degree of its polynomial. Thus $x\mapsto\psi(ax)$ runs through the
characters as $a$ runs through the field. We write $\psi$ for $F$ and
$\psi_E$ for $E$. Fix a flag $U_0\subset\cdots\subset U_k$ in $F$ with
$|U_h|=b^h$, and let $U_h^\perp$ denote its annihilator under the trace
pairing. Put $s_i=b^{4(k+i)}$ and $A^*(\zeta)=\sum_{x\in A}\psi(\zeta x)$
for $A\subset F$.

\subsection{Two factors}

We shall use sums $A_i+B_a$ and exchange the second factors between
two such sums. We need all choices of $i,a$ to work simultaneously.

\begin{lemma}\label{factors}
There are sets $A_i,B_i\subset F$ of size $s_i$ for $i\in I$ such that
addition on $A_i\times B_a\times U_k$ is injective for all $i,a\in I$.
For $\zeta\ne0$ both $A_i^*(\zeta)/\sqrt{s_i}$ and
$B_i^*(\zeta)/\sqrt{s_i}$ are integers bounded in absolute value by
an absolute constant.
\end{lemma}
\begin{proof}
For each factor independently, let $P=\GF(2^{8(k+i)})$, so
$|P|^2=s_i$. Take the image of the graph
\[
 (x,y,xy,x^2y,\ldots,x^{62}y)\in P^{64},\qquad x,y\in P,
\]
under a uniform random binary linear map $P^{64}\to F$.
This is a variant of the graph in~\cite[Lemma~3.1]{CZ}.
With positive probability all maps are onto and all sums of two graph
points, one from each of two prescribed factors $A_i,B_a$, are distinct
modulo $U_k$ for every $i,a$. Indeed, the probability of any failure
is at most
\[
 2k Q\,2^{-512k}+k^2(\max_i s_i)^4 b^k/Q=o(1).
\]
For the first term, a fixed nontrivial character of $F$ pulls back
to the trivial character with probability $|P|^{-64}$. For the second,
two distinct input pairs differ in at least one factor, whose nonzero
difference has uniform image independently of the other map.
This also gives injectivity on each graph.

A nontrivial character of $F$ pulls back under a surjection to a
nontrivial character of $P^{64}$. On the graph its value is
$(-1)^{\Tr_P(\alpha x+yL(x))}$ with $\deg L\le62$ and $\alpha,L$
not both zero. Summing over $y$ and dividing by $|P|$ leaves
\[
 \sum_{x:\,L(x)=0}(-1)^{\Tr_P(\alpha x)}.
\]
If $L=0$ this vanishes since $\alpha\ne0$. Otherwise it is an integer
of absolute value at most $62$.
\end{proof}

\subsection{Disjoint sets and their signs}

Identify $F$ with $E^2$ by a single binary linear isomorphism for all
classes. Following the quadratic construction of~\cite[Section~3]{CZ},
put $L_c(x)=(cx,c^2x)\in F$ for $c,x\in E$.
Fix a class $\{c_i:i\in I\}$. Choose $v_i\in F$, $i\in I$,
linearly independent over $\F_2$. For $u\in F$ let $P_u(i,a,h)$
consist of the labels $(p,q,z,x)\in\V$ satisfying
\begin{equation}\label{eq:set}
 z\in\sqrt{pq}+up+v_i\phi(q)+L_{c_i}(x)+A_i+B_a+U_h .
\end{equation}
Here $i,a\in I$, $0\le h\le k$, and square roots in $F$ are unique.
For a fixed $u$ we require disjointness for different first indices
$i$, whatever the other indices.

Start with $\phi(q)=q$. An intersection for $i\ne j$ requires
\[
 (v_i+v_j)q\in(L_{c_i}+L_{c_j})(E)+A_i+B_a+A_j+B_{a'}+U_k .
\]
The union $\B$ of these bad sets of $q$ has size at most
$k^4|E|(\max_i s_i)^4 b^k\le k^4 b^{83k}$.
Choose one $q_0\notin\B$ and set $\phi(q)=q_0$ for $q\in\B$,
leaving all other values unchanged. Since $\phi(q)\notin\B$ for every $q$, the sets are disjoint as required.

At zero $z$-frequency only the constant coefficient can occur, since
there are exactly $s_i s_a b^h$ choices of $z$ for each $p,q,x$.
For nonzero $z$-frequency $\zeta$ write a character as
\[
 \psi\big(\zeta(\alpha p+\beta q+z)\big)\psi_E(\gamma x),
 \qquad r=(\alpha,\beta,\zeta).
\]
Thus $r$ specifies the restriction to $\T$. Define $\zeta_1,\zeta_2\in E$
by $\psi(\zeta(y_1,y_2))=\psi_E(\zeta_1 y_1+\zeta_2 y_2)$ in our
identification $F=E^2$. They cannot both vanish. In particular,
$\psi(\zeta L_c(x))=\psi_E(H_\zeta(c)x)$, where
$H_\zeta(c)=\zeta_1 c+\zeta_2 c^2$.

Let $g=\one_{P_u(i,a,h)}$ and let $\xi$ be the frequency just described.
For fixed $p,q,x$, put $d=\sqrt{pq}+up+v_i\phi(q)+L_{c_i}(x)$.
By Lemma~\ref{factors} each admissible $z$ occurs once as we add $d$
to the sums from $A_i\times B_a\times U_h$. Thus
\[
 \sum_{z\in F}g(p,q,z,x)\psi(\zeta z)
 =\psi(\zeta d)A_i^*(\zeta)B_a^*(\zeta)b^h\one_{U_h^\perp}(\zeta).
\]
Since $\Tr_F(w^2)=\Tr_F(w)$, we have
$\psi(\zeta\sqrt{pq})=\psi(\zeta^2pq)$. Collecting the remaining terms gives
\begin{align*}
 N\widehat g(\xi)
 &= b^h\one_{U_h^\perp}(\zeta)A_i^*(\zeta)B_a^*(\zeta)
    \sum_{x\in E}\psi_E\big((\gamma+H_\zeta(c_i))x\big)\\
 &\quad{}\times\sum_{q\in F}\psi\big(\zeta(\beta q+v_i\phi(q))\big)
    \sum_{p\in F}\psi\big((\zeta(\alpha+u)+\zeta^2q)p\big).
\end{align*}
The $x$-sum is zero unless
\begin{equation}\label{eq:quad}
 \gamma=H_\zeta(c_i)=\zeta_1 c_i+\zeta_2 c_i^2,
\end{equation}
in which case it equals $|E|$. Write $\xi_i(r)$ for this frequency.
The $p$-sum is zero unless $\zeta(\alpha+u)+\zeta^2q=0$, in which
case it equals $Q$. Thus only $q=q_*=(\alpha+u)/\zeta$ survives in
the $q$-sum. Dividing by $N=Q^3|E|$ gives
\begin{equation}\label{eq:fourier}
 \widehat{\one_{P_u(i,a,h)}}(\xi_i(r))=
 Q^{-2} b^h\one_{U_h^\perp}(\zeta) A_i^*(\zeta)B_a^*(\zeta)
 \,\psi\big(\zeta(\beta q_*+v_i\phi(q_*))\big).
\end{equation}

When $q_*\notin\B$, the last factor in \eqref{eq:fourier} is
\begin{equation}\label{eq:sign}
 \psi((\alpha+u)\beta)\,\psi(\alpha v_i)\,\sigma_i,
 \qquad \sigma_i=\psi(uv_i).
\end{equation}
For two coefficients at the same restriction in one chain, the
first sign cancels in their product, and the second is independent of $u$. We may choose the signs $\sigma_i$
arbitrarily by choosing $u$, since the $v_i$ are independent and
the trace pairing is nondegenerate.

\section{Cancelling a pair at all subsequent times}

We now construct the chains for the fixed class. Distinguish the times
at which sets are introduced from the times at which we take cuts.
Even when no new set is introduced, we enlarge the existing sets and
take a cut.

A chain of depth $t\in I$ has one parameter $u$ and a cut at \emph{every} time
$l\in I$. At selected times $j\ge t$, spaced more than $t$ apart,
we introduce one or two pairs $(i,a)$ with $j-t\le i,a\le j$.
Each first index $i$ occurs at most once in the chain. A pair
introduced at time $j$ contributes the set
\begin{equation}\label{eq:age}
 P_u(i,a,t+l-j)\qquad(l\ge j)
\end{equation}
to the cut at time $l$. Take the union of all contributions, including
the empty union if necessary. Since $t\le j$, the flag index is at most
$l$. The sets in a cut are disjoint, and the cuts are nested by the flag. Give the cut at time $l$ weight
\[
 w_l=b^{-t}Q^4/s_l^2.
\]
Averaging over $\T$ costs $Q^3 b^{-t}$ coordinates by invariance
under $U_t$ in the $z$ variable. Thus the coefficient of this cut
in each scalar coordinate is simply $Q/s_l^2$.

For fixed $r$, multiply each coefficient in \eqref{eq:fourier}
by $\sqrt{w_l}$, obtaining a vector $y_l$ indexed by $i$, with zeros
for absent indices. By \eqref{eq:gram} we add $y_ly_l^{\mathsf T}$
over cuts and chains, then identify $i$ with $\xi_i(r)$, summing
entries that coincide. We work first with the indices $i$, since
two of them may give the same frequency.

\subsection{The recursive rule}

The initial chain has depth zero, $u=0$, and introduces $(j,j)$
at each time $j$. In any chain we correct every pair of contributions
introduced at \emph{different} times. The two contributions introduced
together in a new chain will themselves be the correction for a pair
in its parent.

Suppose a chain of depth $t$ introduces $(i,a)$ at time $j-D$ and
$(i',a')$ at time $j$, where $D>0$. Put $T=t+D$, the flag index
of the older set when the two first occur together. In a new chain
of depth $T$ introduce at time $j$ the two pairs
\begin{equation}\label{eq:swap}
 (i,a'),\qquad(i',a),
\end{equation}
and choose their signs in \eqref{eq:sign} to reverse the product
$\sigma_i\sigma_{i'}$ of the parent.

To see why this works, suppose \eqref{eq:sign} holds for both chains.
At \emph{every} time $l\ge j$ the parent uses flag indices
$T+l-j$ and $t+l-j$, and the child uses $T+l-j$ twice. Both products
of support indicators are therefore $\one_{U_{T+l-j}^\perp}(\zeta)$.
The powers of $b$, including the weights, agree since
\[
 b^{-t}b^{T+l-j}b^{t+l-j}=b^{-T}b^{2(T+l-j)}.
\]
The exchange \eqref{eq:swap} preserves the product
$A_i^*B_a^* A_{i'}^* B_{a'}^*$, and the signs are opposite. Thus
the two mixed entries cancel at every time $l\ge j$. The exchange
will also keep the diagonal entries bounded.

\paragraph{Grouping the corrections.}
Within a given parent, fix $D$, the choice of first or second pair
at each of the times $j-D,j$, and the residue of $j$ modulo $T+1$.
Use one child for all corrections with these data. At a given $j$
the data specify the two parent contributions uniquely.
The indices of the older pair lie in $[j-D-t,j-D]$ and those of
the younger in $[j-t,j]$. Thus all four indices in \eqref{eq:swap}
lie in $[j-T,j]$, and $j\ge T$ since $j-D\ge t$.

Introduction times in this child differ by at least $T+1$, so their
intervals $[j-T,j]$ are disjoint. In particular, no first index
occurs twice in the child. We may therefore keep the parent's sign
at $i$ and reverse it at $i'$ for each correction in the group.
By \eqref{eq:sign} one choice of $u$ for the child realises all these
signs simultaneously.

\paragraph{An example.}
Suppose $k\ge4$. In the initial chain consider consecutive times
$j-1,j$ with $j$ odd. The corrections for all such $j$ share a child
of depth one. Its first two introductions are
\[
 \begin{array}{c|cc}
  \text{time}&\multicolumn{2}{c}{\text{pairs introduced}}\\ \hline
  1 &(0,1)&(1,0)\\
  3 &(2,3)&(3,2)
 \end{array}.
\]
At time $3$ there are six unordered pairs of contributions in this
child. The two within rows correct terms of the initial chain.
In particular, the correction made at time $1$ is still in force.
The four pairs between rows need corrections of their own.
For instance, $(0,1)$ and $(2,3)$ have $D=2$, so at time $3$ a
grandchild of depth $1+2=3$ introduces $(0,3)$ and $(2,1)$.

\paragraph{Why this accounts for every mixed term.}
Depth increases strictly and is at most $k-1$, so the recursion is
finite. Fix a cut time $l$ and a restriction $r$ for which
\eqref{eq:sign} holds in every chain. Consider each occurrence of
a mixed product $y_l(i)y_l(i')$ separately, keeping track of its
chain. If the two contributions were introduced at different times,
the grouping rule assigns them to exactly one child. Their correction
was introduced there at the later of the two times, so it is present
at $l$. Conversely, two contributions introduced together must
belong to a child, since the initial chain introduces only one pair
at a time. The child was assigned just one correction at that time,
which determines the unique parent product at $l$. Hence the two
types of occurrences are in bijection. Matched products cancel in
both orientations before we identify coincident frequencies.

\subsection{Cost of the corrections}

Since $D>t$, we have $T+1\le2D$. A parent has at most $4(T+1)\le8D$
children for a given $D$, each costing $b^{-D}$ times as much as the
parent. The ratio of their total cost, summed over all $D$, to the
parent's cost is at most
\[
 \sum_{D\ge1}8D b^{-D}=\frac{128}{225}<1.
\]
Summing over generations gives
\begin{equation}\label{eq:total}
 \sum_{\text{chains}} b^{-t}=O(1).
\end{equation}
Thus all translations cost $O(Q^3)$ coordinates per class.

\subsection{Bounding the weights}

We bound the absolute row sums without any sign assumption.
For $(i,a)$ introduced at time $j$ at depth $t$, we have
\[
 \max(i,a)\le j,\qquad \min(i,a)\le j-t/2.
\]
Indeed, in \eqref{eq:swap} each new pair receives one index from
the earlier introduction, at time $j-D$ with $D>T/2$. The assertion
also holds at depth zero. By Lemma~\ref{factors} and \eqref{eq:fourier},
for $l\ge j$ we obtain
\[
 |y_l(i)|\le C_1 b^{-t/2} b^{t+l-j}\frac{\sqrt{s_i s_a}}{s_l}
 \le C_1 b^{-t/2} b^{-3(l-j)},
\]
since $\sqrt{s_i s_a}/s_l=b^{2(i+a-2l)}\le b^{-t-4(l-j)}$.
At most two pairs are introduced per time, and each first index
occurs only once. Hence both $\max_l\sum_i|y_l(i)|$ and
$\max_i\sum_l|y_l(i)|$ are $O(b^{-t/2})$. Their product bounds every
absolute row sum of $\sum_l y_ly_l^{\mathsf T}$.
By \eqref{eq:total} the bound over all chains is $O(1)$.
Identifying coincident frequencies increases it by at most a factor
two, since \eqref{eq:quad} has at most two solutions $c$ for a given
$\gamma$.

\subsection{Exceptional restrictions}

In a fixed class call $r$ with $\zeta\ne0$ exceptional if
$q_*=(\alpha+u)/\zeta\in\B$ for some chain.
Each chain accounts for at most $Q^2|\B|$ such $r$, since
$\alpha\mapsto q_*$ is bijective for fixed $\beta,\zeta$.
Each term of \eqref{eq:total} is at least $b^{1-k}$, so there are
$O(b^k)$ chains. The number of exceptional restrictions is at most
\[
 O(b^k Q^2 k^4 b^{83k})=o(Q^3/k^2).
\]

Sum the matrices \eqref{eq:gram} of all chains in this class to obtain $G$.
Entries between distinct restrictions vanish by \eqref{eq:gram}.
Within each nonexceptional restriction only diagonal entries remain.
At each exceptional restriction at most $k$ frequencies $\xi_i(r)$ occur.
Thus the number of nonzero unordered off-diagonal pairs in $G$ is at most
\[
 o(Q^3/k^2)\binom{k}{2}=o(Q^3).
\]

We apply Lemma~\ref{pairs} once to the whole matrix $G$.
For fixed $h=\xi+\nu$, the positive and negative entries paired
in the lemma may belong to different restrictions. Every cut satisfies
the hypothesis. It is a disjoint union of sets \eqref{eq:set}, whose
indicators have no nonconstant frequency with $\zeta=0$. In particular,
their coefficients vanish at every nonzero frequency trivial on $\T$.
The lemma costs $o(Q^3)$ additional coordinates. The resulting weights,
the absolute row sums of $G$, are uniformly bounded and supported on
the same frequencies.

\subsection{A positive fraction of equal weights}

Combine the maps for all $|E|/k$ classes. The cost is $O(N/k)$.
By \eqref{eq:quad} each frequency receives contributions from at most
two classes, since the $c_i$ run through $E$ once. Hence there is an
absolute integer bound $M\ge2$ on the weights.

For $\zeta\notin U_1^\perp$ only the newly introduced set in each
initial cut survives in \eqref{eq:fourier}. There are no mixed entries
at these restrictions, even in the exceptional case. Before identifying
coincident frequencies, the weight from index $i$ is therefore
\[
 m_i(\zeta)=\frac{A_i^*(\zeta)^2B_i^*(\zeta)^2}{s_i^2},
\]
an integer by Lemma~\ref{factors}. To compute its mass put
$D_i=A_i+B_i$. We have $D_i^*=A_i^*B_i^*$, and the $s_i^2$ elements
of $D_i$ are distinct modulo $U_1$. Orthogonality gives
\[
 \sum_{\zeta\in F} D_i^*(\zeta)^2=Q s_i^2,\qquad
 \sum_{\zeta\in U_1^\perp} D_i^*(\zeta)^2=(Q/b)s_i^2.
\]
Indeed, the second sum counts, with factor $Q/b$, the ordered pairs
in $D_i$ whose difference belongs to $U_1$.

Thus $\sum_{\zeta\notin U_1^\perp}m_i(\zeta)=(1-1/b)Q$.
There are $Q^2$ choices of $\alpha,\beta$ and $|E|$ indices across
the classes. Adding coincident weights preserves the total, so the
weights on $\zeta\notin U_1^\perp$ have total mass $(1-1/b)N$. Some integer between
$1$ and $M$ therefore occurs at least $(1-1/b)N/M^2$ times.
This proves Proposition~\ref{prop} and completes the proof of
Theorem~\ref{thm}.

\paragraph{AI statement.} The proof was found by GPT-6.3 Astra.

\end{document}